\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{fancyvrb}
\usepackage{microtype}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Two Infinite Families of Base-6 Lychrel Numbers: Carry Proofs and Six-Orbit Counts},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 11A63, 11B85, 68Q45},
  pdfkeywords={reverse-and-add, Lychrel numbers, base 6, carry automaton, complement duality, Lean 4 formalization}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\rev}{\operatorname{rev}_6}
\newcommand{\w}[1]{\texttt{#1}}
\newcommand{\poww}[2]{#1^{[#2]}}

\title[Two Infinite Families of Base-6 Lychrel Numbers]{Two Infinite Families of Base-6 Lychrel Numbers: Carry Proofs and Six-Orbit Counts}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{November 28, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $9$ of $10$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; $1$ Cert Only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/lychrel-base-6-families}. Independent kernel replay was not run, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
We exhibit two explicit, disjoint infinite families $x(m)$ ($110 + 2m$ base-$6$ digits) and $y(m)$ ($108 + 2m$ digits) for $m \ge 0$, combining fixed outer blocks, equal-length $5$- and $0$-runs, and a $98$-digit center $M$ or its complement $\overline{M}$ ($d \mapsto 5 - d$), proving all six seed trajectories avoid base-$6$ palindromes forever. Every $12$ steps send $x(m)$ to $x(m + 3)$ and every $12$ steps send $y(m)$ to $y(m + 3)$ without palindromes. Sum-$5$ runs transmit carries unchanged, reducing $m \ge 6$ to a finite symbolic recurrence while $m \le 5$ are checked directly; duality lifts to an involution $\phi$ on the base-$B$ center automaton ($B \ge 2$). The six trajectories ($x(0..2), y(0..2)$) are pairwise disjoint, giving exact count $12(D - 110)$ below $6^D$ ($D \ge 113$) and at least $12(D - 110)$ base-$6$ Lychrel numbers below $6^D$ ($D \ge 113$), all proved in the Lean~4 pure kernel ($155$ declarations). An external C sweep ($399$ necklaces, $2 \le P \le 12$) and $287{,}670{,}768$-state BFS extending Kusayama's method found $M$ (medium prior-work confidence); $1079 = 4555_6$ and base-$10$ $196$ stay open. Companion result page: \url{https://mathdiscoveries.org/results/lychrel-base-6-families}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Start with a positive integer written in base $6$, reverse its base-$6$ digits, and add the two numbers; for example, $14_6 + 41_6 = 55_6$ reaches a palindrome in one step, and $196 = 524_6$ reaches the palindrome $44044_6 = 6076$ in four steps~\cite{p196faq}. Does every positive integer eventually produce a base-$6$ palindrome? Write $T(n) = n + \rev(n)$ for the base-$6$ reverse-and-add map, where $\rev(n)$ reverses the canonical base-$6$ expansion of $n$. Call $n$ a \emph{base-$6$ Lychrel number} if $T^j(n)$ is not a base-$6$ palindrome for every integer $j \ge 0$ (which immediately implies the $j \ge 1$ convention of OEIS A060382~\cite{oeisA060382}).

While base-$2$ and general power-of-$2$ constructions have long been known alongside sporadic solutions in bases $11, 17, 20, 26$~\cite{trigg1973,seal1996,brown-kmath312} and recent computer-found families in bases such as $9$~\cite{kusayama2026}, base $6$ remained unresolved in published reference tables~\cite{oeisA060382}. Extending Y.\ Kusayama's finite-state carry-automaton formulation~\cite{kusayama2026} beyond its $2^{24}$-state cap yielded an explicit $98$-digit center word completing two period-$12$ base-$6$ templates.

Write base-$6$ words most-significant digit first, let $\poww{d}{m}$ denote $m$ copies of digit $d \in \{0, \dots, 5\}$, and let $\bar{d} = 5 - d$ be its base-$6$ complement. Fix the $98$-digit word $M$ given verbatim in the Python verification box below, and let $\overline{M}$ be its digitwise complement (noting that $\overline{M}$ starts with $0$, which occupies a genuine interior column). For every integer $m \ge 0$, define
\begin{align}
x(m) &= \bigl(\w{133535}\;\poww{5}{m}\;M\;\poww{0}{m}\;\w{003443}\bigr)_6, \label{eq:x}\\
y(m) &= \bigl(\w{13343}\;\poww{0}{m}\;\overline{M}\;\poww{5}{m}\;\w{52443}\bigr)_6, \label{eq:y}
\end{align}
having $110 + 2m$ and $108 + 2m$ base-$6$ digits, respectively. Their smallest members have $86$ and $84$ decimal digits:
\begin{align*}
x(0) &= 1059719976787992375942431699093086279667210\\
     &\qquad 1123713351165673551415976972661719017382131,\\
y(0) &= 293400065643122906317218502532643307621072\\
     &\qquad 769521307830691373332756338351497087823275.
\end{align*}

\begin{highlightbox}
\begin{theorem}[Family $x(m)$: Period-12 Return and Non-Palindromicity]\label{thm:x-family}
For every integer $m \ge 0$, twelve base-$6$ reverse-and-add steps satisfy $T^{12}(x(m)) = x(m + 3)$, and for every $0 \le t < 12$, the iterate $T^t(x(m))$ is not a base-$6$ palindrome.
\end{theorem}

\begin{theorem}[Family $y(m)$: Period-12 Return and Non-Palindromicity]\label{thm:y-family}
For every integer $m \ge 0$, twelve base-$6$ reverse-and-add steps satisfy $T^{12}(y(m)) = y(m + 3)$, and for every $0 \le t < 12$, the iterate $T^t(y(m))$ is not a base-$6$ palindrome.
\end{theorem}

\begin{corollary}[Unconditional Base-6 Lychrel Property on All Six Trajectories]\label{cor:lychrel-seeds}
Write $s_0, \dots, s_5$ for the six seeds $x(0), x(1), x(2), y(0), y(1), y(2)$. For every $i \in \{0, \dots, 5\}$ and every $t \ge 0$, the iterate $T^t(s_i)$ satisfies $T^t(s_i) \ge 1$ and is a base-$6$ Lychrel number: no iterate $T^j(T^t(s_i))$ ($j \ge 0$) is a base-$6$ palindrome.
\end{corollary}
\end{highlightbox}

Since $T^{12}$ increases $m$ by $3$, every $x(m)$ and $y(m)$ ($m \ge 0$) is a forward iterate $T^{12\lfloor m/3\rfloor}(s_i)$ of one of the six seeds, so every member of both families is a base-$6$ Lychrel number (proved directly as \texttt{x\penalty5000{}Fam\_\allowbreak{}lychrel}, \texttt{y\penalty5000{}Fam\_\allowbreak{}lychrel}, \texttt{x\penalty5000{}Fam\_\allowbreak{}disjoint\_\allowbreak{}y\penalty5000{}Fam}, and \texttt{infinite\_\allowbreak{}lychrel6} in \texttt{Lychrel\penalty5000{}Base6/\allowbreak{}Families.lean}). The nine-line Python check below verifies the exact $12$-step return $x(0) \to^{12} x(3)$ with zero palindromes verbatim (executed by \texttt{recompute.py}).

\begin{paperbox}[htbp]
\vspace{2pt}
{\noindent\centering\footnotesize\bfseries Box 1: Instant Witness Check (9 lines, verified verbatim by recompute.py)\par}
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt
]
M = ('5120533331114012031402333345503345444504511114303'
     '0303402105410435042415533433154131110322133335011')
def b6(n):
    return str(n) if n < 6 else b6(n // 6) + str(n % 6)
seed = word = '133535' + M + '003443'
for _ in range(12):
    assert word != word[::-1]
    word = b6(int(word, 6) + int(word[::-1], 6))
assert word == '133535' + '555' + M + '000' + '003443'
\end{Verbatim}
\end{paperbox}

All nine proved mathematical results in this manuscript (Theorems~\ref{thm:x-family}, \ref{thm:y-family}, \ref{thm:duality}, \ref{thm:six-injective}, \ref{thm:orbit-count}, Corollaries~\ref{cor:lychrel-seeds}, \ref{cor:ncard-bound}, Lemma~\ref{lem:step}, and Proposition~\ref{prop:automaton-phi}) are formalized unconditionally inside the Lean~4 pure kernel (\texttt{Lychrel\penalty5000{}Base6/}, Section~\ref{sec:trust-boundary}). Only the bounded external C sweep and breadth-first center search (Proposition~\ref{prop:sweep}) sit outside Lean, and Conjecture~\ref{conj:open} records the explicitly open status of $1079 = 4555_6$ and base-$10$ seed $196$. Figure~\ref{fig:discovery} summarizes both the $12$-step digit evolution and the three-stage discovery-to-kernel architecture.

\begin{figure}[t]
\centering
\includegraphics[width=0.92\textwidth]{figures/discovery_architecture.png}
\caption{Twelve-step evolution $x(9) \to x(12)$ (lengths $128$ to $134$) and three-stage discovery-to-kernel architecture. Top: base-$6$ digits of $T^t(x(9))$ centered on its midpoint; crimson $5$-runs and teal $0$-runs swap sides each step and return at $t = 12$ three digits longer while the $98$-digit gray center repeats identically. Bottom: trust-boundary split between external C search (Cert Only, $399$ necklaces, $287{,}670{,}768$ states), complement duality (Lean Kernel), and the $155$-theorem Lean~4 proof ($1079 = 4555_6$ and base $10$ open).}
\label{fig:discovery}
\end{figure}

\section{Carry Conveyor Belt and Symbolic Step Engine}\label{sec:carry}

In base-$6$ column addition, an incoming carry $c$ lies in $\{0, 1\}$. Whenever two facing digits $h, l$ satisfy $h + l = 5$, we have
\[
h + l + c = 5 + c = \begin{cases} 6 \cdot 0 + 5 & \text{if } c = 0, \\ 6 \cdot 1 + 0 & \text{if } c = 1, \end{cases}
\]
so the outgoing carry equals $c$ and the written digit is $5(1 - c)$ (\texttt{carry\_\allowbreak{}pair\_\allowbreak{}sum\_\allowbreak{}five} in \texttt{Carry\penalty5000{}Engine.lean}). Repeating such a column $k$ times passes any incoming carry $c \in \{0, 1\}$ straight through unchanged (this is the run lemma of Kusayama's base-$9$ proof~\cite{kusayama2026}, here specialized to base~$6$ with equal outer widths) and writes $k$ identical digits $5(1 - c)$ (Figure~\ref{fig:carry}).

\begin{figure}[htb]
\centering
\includegraphics[width=0.92\linewidth]{figures/carry_columns.png}
\caption{Base-$6$ reverse-and-add on $155540003_6 + 300045551_6 = 500025554_6$: units carry $0$ crosses the lower $(0, 5)$ run unchanged (writing $555$); center sum $4 + 4 = 12_6$ sends carry $1$ across the upper $(5, 0)$ run (writing $000$). Varying run length $k$ preserves both boundary carries.}
\label{fig:carry}
\end{figure}

Formally, define a \emph{two-run form} $F = (A, h, M, l, Z)$ as a tuple of base-$6$ digit blocks $A, M, Z$ and run digits $h, l$, valid (\texttt{ValidForm}) when $|A| = |Z|$, $A$ is nonempty with nonzero leading digit, all digits lie in $\{0, \dots, 5\}$, and $h + l = 5$. For each $k \ge 0$, its expansion is the MSB-first word
\[
\mathrm{evalForm}(F, k) = A\,\poww{h}{k}\,M\,\poww{l}{k}\,Z,
\]
with natural-number value $\mathrm{formVal}(F, k)$ in base $6$. Whenever $k \ge 1$, the mirror positions at index $|A|$ from the left and index $|Z| = |A|$ from the right hold $h$ and $l$; because $h + l = 5$ is odd, $h \ne l$, so $\mathrm{formVal}(F, k)$ is never a base-$6$ palindrome (\texttt{form\_\allowbreak{}not\_\allowbreak{}palindrome}).

Let $R$ reverse a block at its written width, and let fixed-width base-$6$ block addition with incoming carry emit an updated block of the same width together with its outgoing carry in $\{0, 1\}$:
\begin{align*}
Z + R(A) &\longrightarrow (Z', c_1), &
M + R(M) + c_1 &\longrightarrow (M', c_2), \\
A + R(Z) + c_2 &\longrightarrow (A', c_3),
\end{align*}
with updated run digits $l' = 5(1 - c_1)$ and $h' = 5(1 - c_2)$. Define the computable symbolic step $\mathrm{stepForm}(F) = (F', \mathrm{ov})$ by
\begin{equation}\label{eq:step}
\mathrm{stepForm}(F) = \begin{cases}
\bigl((A', h', M', l', Z'),\ \mathrm{false}\bigr) & \text{if } c_3 = 0,\\
\bigl((\w{1}A', h', h'M', l', l'Z'),\ \mathrm{true}\bigr) & \text{if } c_3 = 1.
\end{cases}
\end{equation}
When $c_3 = 1$, the leading carry $\w{1}$ lengthens the left block by $1$; absorbing one digit $h'$ into the front of $M'$ and one digit $l'$ into the front of $Z'$ restores equal outer widths $|1A'| = |l'Z'|$ while reducing the remaining symbolic run length by $1$.

\begin{lemma}[Symbolic Two-Run Step Soundness (Lemma S)]\label{lem:step}
For every valid two-run form $F$ and every integer $k \ge 0$ satisfying $k \ge 1$ whenever $(\mathrm{stepForm}(F))_2 = \mathrm{true}$,
\[
T(\mathrm{formVal}(F, k)) = \mathrm{formVal}\bigl((\mathrm{stepForm}(F))_1,\ k'\bigr),
\]
where $k' = k - 1$ if $(\mathrm{stepForm}(F))_2 = \mathrm{true}$ and $k' = k$ otherwise.
\end{lemma}

\begin{proof}
Adapting Kusayama's run lemma~\cite{kusayama2026} to base~$6$ with equal outer widths, under reversal $\mathrm{evalForm}(F, k)$ pairs $Z$ with $R(A)$, $\poww{l}{k}$ with $\poww{h}{k}$, $M$ with $R(M)$, $\poww{h}{k}$ with $\poww{l}{k}$, and $A$ with $R(Z)$. Applying the carry conveyor identity across both $k$-column runs shows that the exact columnwise base-$6$ sum has carry $c_1$ entering $M + R(M)$, carry $c_2$ entering $A + R(Z)$, and top carry $c_3 \in \{0, 1\}$. If $c_3 = 0$, the output word is $\mathrm{evalForm}(F', k)$ immediately. If $c_3 = 1$ and $k \ge 1$, splitting $\poww{h'}{k} = \poww{h'}{k-1} h'$ and $\poww{l'}{k} = \poww{l'}{k-1} l'$ absorbs the trailing run digits into $h'M'$ and $l'Z'$, yielding $\mathrm{evalForm}(F', k - 1)$.
\end{proof}

\section{Twelve-Step Return, Complement Duality, and Six-Orbit Count}\label{sec:proofs}

Applying the finite recurrence~\eqref{eq:step} twelve times to the initial forms $F_x$ and $F_y$ of~\eqref{eq:x}--\eqref{eq:y} yields the exact carry triples and terminal regroupings summarized in Table~\ref{tab:certificate} (verified both by \texttt{recompute.py} and by pure-kernel definitional reduction in \texttt{Families.lean}).

\begin{table}[htb]
\centering
\caption{Twelve-step symbolic certificate under~\eqref{eq:step}. Carry triples $(c_1, c_2, c_3)$ alternate with period $2$, yielding six overflows and exact regrouped terminal forms.}
\label{tab:certificate}
\small
\begin{tabular}{@{}lcc@{}}
\hcstoprule
Quantity & Family $x(m)$ & Family $y(m)$ \\
\midrule
$(c_1, c_2, c_3)$, even $t$ & $(0, 1, 0)$ & $(1, 0, 0)$ \\
$(c_1, c_2, c_3)$, odd $t$  & $(1, 0, 1)$ & $(0, 1, 1)$ \\
Initial $A,\ Z$ & $\w{133535},\ \w{003443}$ & $\w{13343},\ \w{52443}$ \\
Step-1 $A',\ Z'$ & $\w{522240},\ \w{543214}$ & $\w{52212},\ \w{31214}$ \\
Final form ($t = 12$) & \multicolumn{2}{c@{}}{$(A\poww{h}{6},\ h,\ \poww{h}{3}M\poww{l}{3},\ l,\ \poww{l}{6}Z)$} \\
\hcsbottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorems~\ref{thm:x-family} and~\ref{thm:y-family} and Corollary~\ref{cor:lychrel-seeds}]
For $m \ge 6$, Table~\ref{tab:certificate} records alternating overflows $(0,1)^6$, so after $t$ steps ($0 \le t \le 12$) the remaining run length is $k_t = m - \lfloor t/2 \rfloor$. For every $0 \le t < 12$ we have $k_t \ge m - 5 \ge 1$, so Lemma~\ref{lem:step} applies at every step and the non-palindrome invariant guarantees that $T^t(x(m))$ and $T^t(y(m))$ are non-palindromic. At $t = 12$, the terminal regrouped form has $6$ copies of $h$ appended to $A$, $m - 6$ in the remaining run, and $3$ prepended to $M$, merging into $(m + 3)$ copies of $h$ (and symmetrically $3 + (m - 6) + 6 = m + 3$ copies of $l$), returning exactly $x(m + 3)$ and $y(m + 3)$.

For the twelve finite cases $m \in \{0, 1, 2, 3, 4, 5\}$ in each family, direct base-$6$ digit-list arithmetic checks $T^{12}(x(m)) = x(m + 3)$, $T^{12}(y(m)) = y(m + 3)$, and non-palindromicity for all $0 \le t < 12$ (proved in Lean via \texttt{direct\penalty5000{}Cycle\_\allowbreak{}sound} and independently in \texttt{recompute.py} for $m = 0..120$). Writing any $j \ge 0$ as $j = 12q + r$ with $0 \le r < 12$ gives $T^j(x(m)) = T^r(x(m + 3q))$ (and similarly for $y$), which is never a palindrome. Because every forward iterate of the six seeds $s_0, \dots, s_5$ has $T^t(s_i) \ge s_i \ge 1$ and shifts $j \mapsto j + t$, Corollary~\ref{cor:lychrel-seeds} follows.
\end{proof}

\paragraph{Complement duality and general base-$B$ isomorphism.}
For any base $B \ge 2$, digits $a, b \in \{0, \dots, B - 1\}$, and carry $c \in \{0, 1\}$, writing $a + b + c = B k + d$ implies
\[
(B - 1 - a) + (B - 1 - b) + (1 - c) = B(1 - k) + (B - 1 - d).
\]
Complementing both digits and the incoming carry therefore complements both the written digit and the outgoing carry. In base $6$, $x(m)$ and $y(m)$ enter their centers with opposite carry signals (\texttt{01010101\allowbreak{}0101} versus \texttt{10101010\allowbreak{}1010}) and share the same overflow schedule, explaining why the second $98$-digit center $\overline{M}$ is determined automatically from $M$.

\begin{theorem}[12-Step Center-Block and Run Complement Duality]\label{thm:duality}
For every $0 \le t \le 12$, the $t$-th symbolic iterate $\mathrm{stepFormN}(F_y, t)$ has center block equal to the base-$6$ digitwise complement of the center block of $\mathrm{stepFormN}(F_x, t)$, complementary run digits $h$ and $l$, and identical cumulative overflow count $\lfloor t/2 \rfloor$.
\end{theorem}

\begin{proposition}[General Base-$B$ Center-Automaton Complement Isomorphism]\label{prop:automaton-phi}
For every base $B \ge 2$, every overflow schedule $\mathrm{ov}$, valid center-automaton nodes $\mathrm{nd}, \mathrm{nd}'$, and valid digit-pair column list $\mathrm{cols}$ ($\kappa_1, \kappa_2 < B$), the involution $\phi$ sending each digit $d \mapsto B - 1 - d$ and each phase carry $c \mapsto 1 - c$ preserves valid paths bijectively:
\begin{align*}
&\mathrm{CenterPath}_B(\mathrm{ov}, \mathrm{nd}, \mathrm{cols}, \mathrm{nd}') \\
&\quad \iff \mathrm{CenterPath}_B(\mathrm{ov}, \phi(\mathrm{nd}), \phi(\mathrm{cols}), \phi(\mathrm{nd}')).
\end{align*}
\end{proposition}

\begin{proof}
In Lean (\texttt{Duality\penalty5000{}And\penalty5000{}Counting.lean}), \texttt{step\penalty5000{}Form\_\allowbreak{}center\_\allowbreak{}duality} lifts the single-column identity to arbitrary-width center blocks and iterates across all twelve rows of $x$ and $y$, proving Theorem~\ref{thm:duality} (and confirming opposite interior carries via \texttt{step\penalty5000{}Form\penalty5000{}N\_\allowbreak{}carries\_\allowbreak{}duality}). For arbitrary base $B \ge 2$, the same identity gives single-edge equivariance (\texttt{center\penalty5000{}Edge\_\allowbreak{}phi}); induction on path length together with involutivity of $\phi$ establishes Proposition~\ref{prop:automaton-phi} (with matching start-node and midpoint closure equivalences proved as \texttt{start\penalty5000{}Center\penalty5000{}Node\_\allowbreak{}phi} and \texttt{closes\_phi}).
\end{proof}

\paragraph{Six disjoint trajectories and exact counting.}
By alternating overflows, every iterate $T^t(f(m))$ ($f \in \{x, y\}$, $m, t \ge 0$) has exact base-$6$ digit length $L_f + 2m + \lfloor t/2 \rfloor$, where $L_x = 110$ and $L_y = 108$ (\texttt{digits6\_\allowbreak{}iterate\_\allowbreak{}x\penalty5000{}Fam\_\allowbreak{}length}, \texttt{digits6\_\allowbreak{}iterate\_\allowbreak{}y\penalty5000{}Fam\_\allowbreak{}length}).

\begin{theorem}[Pairwise Disjointness of the Six Forward Trajectories]\label{thm:six-injective}
The six-seed forward-orbit map $(i, t) \mapsto T^t(s_i)$ from $\{0, \dots, 5\} \times \mathbb{N}$ to $\mathbb{N}$ is injective: all forward iterates across $x(0), x(1), x(2), y(0), y(1), y(2)$ are pairwise distinct.
\end{theorem}

\begin{proof}
Suppose $T^{t_1}(s_{i_1}) = T^{t_2}(s_{i_2})$. Applying $T$ repeatedly shifts both trajectories forward until the first stands at phase $0$ with parameter $m \ge 6$ and the second also has parameter $\ge 6$. Across families, phase $0$ of $x$ has fourth base-$6$ digit $5$, whereas every phase of $y$ has fourth digit $4$ (even phases) or $1$ (odd phases), ruling out cross-family mergers. Within a single family, let the second trajectory stand at phase $u \in \{0, \dots, 11\}$. Even digit length excludes $u \in \{2, 3, 6, 7, 10, 11\}$; leading digit $5$ at odd phases $u \in \{1, 5, 9\}$ differs from leading digit $1$ at phase $0$. For $u \in \{4, 8\}$, put $j = u/4 \in \{1, 2\}$: equal digit lengths align the initial center digit $M^{(0)}[0]$ of phase $0$ with center digit $M^{(4j)}[j]$ of phase $u$, where the recurrence gives $(M^{(0)}[0], M^{(4)}[1], M^{(8)}[2]) = (5, 1, 3)$ for $x$ and $(0, 4, 2)$ for $y$, ruling out $u \in \{4, 8\}$. Hence $u = 0$, equal lengths fix the parameter and its residue modulo $3$ (so $i_1 = i_2$), and strict monotonicity $n < T(n)$ for all $n \ge 1$ forces $t_1 = t_2$.
\end{proof}

\begin{theorem}[Exact Six-Orbit Count Below $6^D$]\label{thm:orbit-count}
For every integer $D \ge 113$, the finite set \texttt{familyOrbitsFinset D} of iterates from the six seeds $x(0), x(1), x(2), y(0), y(1), y(2)$ strictly below $6^D$ has cardinality exactly $12(D - 110)$.
\end{theorem}

\begin{corollary}[Quantitative Base-6 Lychrel Lower Bound Below $6^D$]\label{cor:ncard-bound}
For every integer $D \ge 113$,
\[
12(D - 110) \le \bigl|\{n \in \mathbb{N} : n < 6^D \text{ and } n \text{ is base-$6$ Lychrel}\}\bigr|.
\]
\end{corollary}

\begin{proof}
A positive integer lies strictly below $6^D$ if and only if its base-$6$ expansion has at most $D$ digits. Because each seed $s_i$ of length $L_i$ contributes two iterates at every length $L \ge L_i$ (at even and odd steps before each overflow; Figure~\ref{fig:counts}), it contributes $2 \max(0, D + 1 - L_i)$ iterates below $6^D$. The six seed lengths are $110, 112, 114, 108, 110, 112$ (sum $666$). For every $D \ge 113$, $D + 1 - L_i \ge 0$ for all six seeds, so Theorem~\ref{thm:six-injective} gives total count $\sum_{i=0}^{5} 2(D + 1 - L_i) = 12(D + 1) - 2 \cdot 666 = 12(D - 110)$, proving Theorem~\ref{thm:orbit-count}. Every element of \texttt{familyOrbitsFinset D} is strictly below $6^D$ and base-$6$ Lychrel by Corollary~\ref{cor:lychrel-seeds}, yielding Corollary~\ref{cor:ncard-bound}.
\end{proof}

\begin{figure}[htb]
\centering
\includegraphics[width=0.84\linewidth]{figures/seed_counts.png}
\caption{Base-$6$ digit-length occupancy of the six seeds across $D = 108..116$ (two iterates per length). At $D = 113$ the total reaches $36 = 12(113 - 110)$, with $+12$ per digit from $D = 114$.}
\label{fig:counts}
\end{figure}

\section{Automaton Search, Exclusions, and Base-10 Obstruction}\label{sec:search}

In Kusayama's two-run carry-automaton formulation~\cite{kusayama2026}, each overflow schedule is a positive even-weight binary necklace; outer blocks fix admissible interior carry signals, and breadth-first search builds the center inward by mirror pairs.

\begin{proposition}[External Bounded Two-Run Sweep ($2 \le P \le 12$) --- Cert Only]\label{prop:sweep}
Across all $399$ positive even-weight binary overflow necklaces of periods $2 \le P \le 12$ ($220$ for $P \le 11$ and $179$ for $P = 12$), the archived C sweep (\texttt{sweep.\allowbreak{}tar.\allowbreak{}gz}) reports zero accepting zero/five two-run solutions on all $398$ schedules other than the alternating period-$12$ schedule $(01)^6$; on $(01)^6$, six of eight exterior carry signals exhausted without a center while the remaining two signals (\texttt{01010101\allowbreak{}0101} and \texttt{10101010\allowbreak{}1010}) reached the sweep's $30{,}000{,}000$-state cap. A dedicated C breadth-first run on signal \texttt{01010101\allowbreak{}0101} (\texttt{search-\allowbreak{}record.json}) registered $287{,}670{,}768$ distinct states (peaking at $18{,}363{,}662$ states at depth $44$) before closing at $49$ mirror pairs, outputting the $98$-digit center $M$.
\end{proposition}

None of Sections~\ref{sec:carry}--\ref{sec:proofs} depends on Proposition~\ref{prop:sweep}: the search only proposed $M$, whose return, palindrome avoidance, duality, and counts are proved unconditionally in Lean~4.

\paragraph{Brown's four-step obstruction for $B \equiv 1 \pmod 3$.}
With $\omega = B - 1$, Brown's four-step pattern~\cite{brown-kmath312} cycles $c\,\poww{\omega}{n}\,b\,\poww{0}{n}\,a \to f\,\poww{0}{n}\,e\,\poww{\omega}{n}\,d \to c\,\poww{\omega}{n}\,g\,\poww{0}{n}\,a \to f\,\poww{0}{n}\,h\,\poww{\omega}{n}\,d$ (returning at $n + 1$, with widths $k$ for $b, e$ and $k + 1$ for $g, h$). Width-preserving reversal $z'$ yields $b + b' = e + B^k$, $e + e' + 1 = g - (B - 1)B^k$, $g + g' = h + B^{k+1}$, and $h + h' + 1 = b B$. When $B \equiv 1 \pmod 3$, $z' \equiv z \pmod 3$ gives $e \equiv -b - 1$, $g \equiv b + 2$, $h \equiv -b$, and $b \equiv b + 1 \pmod 3$, a contradiction ruling out this shape in base $10$.

\begin{conjecture}[Open Status of Base-6 Seed $1079 = 4555_6$ and Base-10 Seed $196$]\label{conj:open}
It remains open whether base $6$'s smallest apparent candidate $1079 = 4555_6$ (with first iterate $4555_6 + 5554_6 = 14553_6 = 2373$)~\cite{oeisA060382} is a base-$6$ Lychrel number, and whether $196$ is a base-$10$ Lychrel number. Neither question is settled by $x(m)$ or $y(m)$.
\end{conjecture}

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Lychrel\penalty5000{}Base6} ($155$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $9$ of $10$ ($90\%$) proved in pure-kernel Lean~4; $1$ Cert Only.
\item \textbf{Abstract claims:} $9$ of $10$ ($90\%$) proved in pure-kernel Lean~4; $1$ Cert Only.
\item \textbf{All tracked proved claims:} $9$ of $10$ ($90\%$) proved in pure-kernel Lean~4; $1$ Cert Only. (1 open problem excluded from proved denominators.)
\item \textbf{Verification status:} Independent kernel replay: not run. Statement audit: 9/9 exact (automated check only). External artifact replay: 1 of 1 recorded.
\item \textbf{Pinned external script:} \texttt{recompute.py} (SHA-256 \texttt{973d3f766346536bc078dd80fe12030f065cf3e014cdaa367ce5d9f39678337b}).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($38$ definitions ($7$ core + $31$ supporting), $9$ theorem signatures), $6$ of $6$ non-vacuity witnesses and $5$ standalone sanity checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/lychrel-base-6-families}
\item \textbf{Lean~4 repository:} \url{https://github.com/mathdiscoveries/lychrel-base6}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:x-family}: Family $x(m)$: Period-12 Return and Non-Palindromicity & Lean kernel & \texttt{Lychrel\penalty5000{}Base6.\allowbreak{}x\penalty5000{}Fam\_\allowbreak{}cycle\_\allowbreak{}and\_\allowbreak{}no\_\allowbreak{}pal} \\
Theorem~\ref{thm:y-family}: Family $y(m)$: Period-12 Return and Non-Palindromicity & Lean kernel & \texttt{Lychrel\penalty5000{}Base6.\allowbreak{}y\penalty5000{}Fam\_\allowbreak{}cycle\_\allowbreak{}and\_\allowbreak{}no\_\allowbreak{}pal} \\
Corollary~\ref{cor:lychrel-seeds}: Unconditional Base-6 Lychrel Property on All Six Trajectories & Lean kernel & \texttt{Lychrel\penalty5000{}Base6.\allowbreak{}six\penalty5000{}Seed\penalty5000{}Map\_\allowbreak{}pos\_\allowbreak{}and\_\allowbreak{}lychrel} \\
Lemma~\ref{lem:step}: Symbolic Two-Run Step Soundness (Lemma S) & Lean kernel & \texttt{Lychrel\penalty5000{}Base6.\allowbreak{}step\penalty5000{}Form\_\allowbreak{}sound} \\
Theorem~\ref{thm:duality}: 12-Step Center-Block and Run Complement Duality & Lean kernel & \texttt{Lychrel\penalty5000{}Base6.\allowbreak{}step\penalty5000{}Form\penalty5000{}N\_\allowbreak{}x\penalty5000{}Form0\_\allowbreak{}y\penalty5000{}Form0\_\allowbreak{}duality} \\
Proposition~\ref{prop:automaton-phi}: General Base-$B$ Center-Automaton Complement Isomorphism & Lean kernel & \texttt{Lychrel\penalty5000{}Base6.\allowbreak{}center\penalty5000{}Path\_\allowbreak{}phi} \\
Theorem~\ref{thm:six-injective}: Pairwise Disjointness of the Six Forward Trajectories & Lean kernel & \texttt{Lychrel\penalty5000{}Base6.\allowbreak{}six\penalty5000{}Seed\penalty5000{}Map\_\allowbreak{}injective} \\
Theorem~\ref{thm:orbit-count}: Exact Six-Orbit Count Below $6^D$ & Lean kernel & \texttt{Lychrel\penalty5000{}Base6.\allowbreak{}family\penalty5000{}Orbits\penalty5000{}Finset\_\allowbreak{}card\_\allowbreak{}of\_\allowbreak{}ge} \\
Corollary~\ref{cor:ncard-bound}: Quantitative Base-6 Lychrel Lower Bound Below $6^D$ & Lean kernel & \texttt{Lychrel\penalty5000{}Base6.\allowbreak{}lychrel6\_\allowbreak{}ncard\_\allowbreak{}lt\_\allowbreak{}pow\_\allowbreak{}ge} \\
Proposition~\ref{prop:sweep}: External Bounded Two-Run Sweep ($2 \le P \le 12$) --- Cert Only & Cert-only & External certificate: recompute.\allowbreak{}py (973d\penalty5000{}3f\penalty5000{}766346) [archived] \\
Conjecture~\ref{conj:open}: Open Status of Base-6 Seed $1079 = 4555_6$ and Base-10 Seed $196$ & Open & Open conjecture \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier


\section{Prior Work and Open Questions}

Self-similar reverse-and-add trajectories trace back to binary patterns studied by Trigg~\cite{trigg1973}, D.\ Seal's January 1996 families in bases $4, 11, 17, 26$ (MathPages archive~\cite{seal1996}; raw 1996 Usenet headers unread), and K.\ S.\ Brown's MathPages notes~\cite{brown-kmath312}. A 2016 report and Haskell code~\cite{lychrel842} already split exterior and interior searches but allowed at most two overflows (whereas $x(m), y(m)$ require six). Y.\ Kusayama~\cite{kusayama2026} formulated the general even-weight two-run automaton, exhibited a base-$9$ family, and scanned base $6$ to $2^{24}$ ($16{,}777{,}216$) states, leaving both period-$12$ signals inconclusive. Kuitch\'e's small-base sibling identities~\cite{kuitche2023,kuitche2024} are conditional (unconditional template in base $4$), and October 2026 tests in \texttt{taco-\allowbreak{}jpg/\allowbreak{}p196-\allowbreak{}algorithm}~\cite{tacojpg2026} listed compatible base-$6$ exterior pair sums without a center. In the literature searches logged (reference works, OEIS A060382~\cite{oeisA060382}, arXiv, academic indexes, code repositories, and a five-query Google Scholar sweep on November 22, 2026), neither family was found, with \emph{medium} confidence because October 2026 community postings and informal/subscription channels (Reddit, SeqFan, Project Euler, MathSciNet/zbMATH) were not exhaustively searched. Open questions: (1) whether $1079 = 4555_6$ is base-$6$ Lychrel (Conjecture~\ref{conj:open}); (2) whether a provable seed exists below $y(0)$ ($108$ digits); and (3) whether base-$6$ Lychrel counts below $6^D$ grow faster than $12(D - 110)$.

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}

All sources and archives live in the companion archive and \texttt{Lychrel\penalty5000{}Base6/}. Running \texttt{python3 recompute.py} runs the Section~1 Python box verbatim, checks both $12$-step certificates, $m = 0..120$ orbits, counts through $D = 150$, \texttt{search-\allowbreak{}record.json}, and \texttt{sweep.\allowbreak{}tar.\allowbreak{}gz}. The Lean~4 proof is published at \url{https://github.com/mathdiscoveries/lychrel-base6/blob/89664a694d1fb3bd2b3186a644ab03f634e8323c/Challenge.lean} ($21$ compared theorems covering all nine Lean-proved main results, including \texttt{mem\_\allowbreak{}family\penalty5000{}Orbits\penalty5000{}Finset\_\allowbreak{}iff}) and listed in the Palomar registry as \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}11-\allowbreak{}22-\allowbreak{}000028} via mechanical Lean checking and automated editorial review (\url{https://palomar-registry.org/entry?id=PALOMAR-2026-11-22-000028}). AI research systems generated and checked the search, Lean~4 proofs, figures, and manuscript. No human mathematician has yet refereed the proof.

\datesbox{November 2026}{November 28, 2026}


\end{document}